%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Linear circuits for Fourier transforms with dense error},pdfauthor={Mark Gladden}}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\nnz}{\operatorname{nnz}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert_F}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\E}{\mathbb E}
\newcommand{\CP}{\mathcal C}
\newcommand{\Copy}{\mathcal T}
\newcommand{\List}{\mathcal L}
\newcommand{\gauss}{\mathcal G}
\newcommand{\eps}{\varepsilon}
\definecolor{deepblue}{RGB}{24,72,114}
\definecolor{ochre}{RGB}{154,74,24}
\title{Linear circuits for Fourier transforms\\with dense error}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a complex linear circuit save a power of the logarithm by approximating many independent Fourier transforms together? For $J$ unitary Fourier transforms of finite abelian groups of order $N$, we prove that any fixed relative Frobenius error below one still requires $\Omega(JN\sqrt{\log N})$ binary gates. The groups may differ, and the circuit and the error may mix all blocks. More generally, the bound scales linearly with the average squared cosine of corresponding block rows down to $2^{-\sqrt{\log_2 N}/32}$. It allows uniquely solvable feedback and joint Zariski limits with low-rank and sparse corrections. The proof tests a single projection of the entire batch by Fourier transforming the block index. We also give a product bound for the wire counts of rectangular layers and a finite-overlap inequality for arbitrary finite abelian subgroup tensors at Euclidean placements.
\end{abstract}

\section{How much of a transform must a circuit compute?}\label{sec:intro}

An exact Fourier transform of order $N$ takes $N(\log N)^{1/2+o(1)}$ binary linear gates in the unrestricted complex model \cite[Theorem~1.1]{FFT}. A circuit approximating it in mean square may alter every coefficient. With many independent signals it can also mix the signals, and the error on one output block may depend on every input. We ask how much of the exact lower bound persists under these freedoms.

All logarithms are binary. Let $J\ge1$ and let $H_1,\ldots,H_J$ be unitary Fourier matrices of finite abelian groups of common order $N\ge2$. Each direction, forward or inverse, can be chosen separately. Put
\[
 D=\bigoplus_{j=1}^J H_j,\qquad n=JN,\qquad m=\log N .
\]
Consider any complex $n$-by-$n$ matrix $M$. Write $M_j,D_j$ for block rows of size $N\times n$ and $M_{jk}$ for an $N$-by-$N$ block. With the Frobenius inner product conjugate linear in its first argument, set
\begin{equation}\label{eq:cos}
 f_j=\frac{|\ip{D_j}{M_j}|^2}{N\norm{M_j}^2},\qquad F=\frac1J\sum_j f_j .
\end{equation}
We assign squared cosine zero whenever one argument vanishes. Leakage into other blocks contributes to the denominator. The minimum of $\norm{D_j-cM_j}^2$ over $c\in\C$ is $N(1-f_j)$. In particular
\begin{equation}\label{eq:error}
 \norm{M-D}\le\eps\sqrt n\quad\Longrightarrow\quad F\ge1-\eps^2 .
\end{equation}
For inputs $x$ with $\E xx^*=I$, $\norm{M-D}^2/n$ is the ratio of expected squared output error to expected squared target norm.

For equal block orders, $F$ is also the best global squared cosine after scaling the block rows independently. Indeed orthogonally projecting $D$ onto the span of the separately embedded $M_j$ gives squared norm $nF$. If $F>0$, the projection itself attains the optimum. Thus the ordinary squared cosine is at most $F$. The matrix $H_1\oplus(-H_2)$ has $F=1$ and global cosine zero. Keeping exactly $k$ of the transforms and setting the other output blocks to zero gives $F=k/J$.

\subsection{Gate and wire bounds}
We use the model of \citet[\S1.1]{FFT}. Each of $s$ scalar states is a complex linear combination of at most two inputs or states, with a unique solution for each input. An output selects and scales one input or state, or returns zero. Fan-out is free. Let $\CP_s(n)$ be the transfers with at most $s$ states and $n$ inputs and outputs. An acyclic binary linear circuit with $s$ gates is allowed. There are no restrictions on coefficient size or conditioning.

\begin{main}[Mixed batches]\label{thm:gate}
For all sufficiently large $N$, uniformly in $J$ and the groups, suppose that
$F\ge 2^{-\sqrt m/32}$. If $M\in\CP_s(n)$, then
\begin{equation}\label{eq:gates}
 \boxed{\displaystyle s\ \ge\ 2^{-104}F n\sqrt m .}
\end{equation}
The same conclusion holds if $M$ belongs to the complex Zariski closure of the sums
\begin{equation}\label{eq:border}
 T+U+V,\qquad T\in\CP_s(n),\qquad
 \rank U\le 2^{-100} F n,\qquad \nnz V\le F n\,2^{\sqrt m/8}.
\end{equation}
Here $\nnz$ counts nonzero entries. Both budgets use $F$ of the limiting $M$.
\end{main}

The closure is taken on the whole sum. All three terms may vary and mix the blocks. With $s=0$, the theorem already rules out approximating $D$ to fixed relative error below one by low rank plus sparsity within these budgets. For fixed $0\le\eps<1$, \eqref{eq:error} and the exact upper bound $O_\eta(JN(1+\log N)^{1/2+\eta})$ for every $\eta>0$ \cite[Theorem~1.1]{FFT} give logarithmic exponent $1/2$ for approximation. At very small overlap the gate bound fails without some cutoff. A diagonal matrix retaining just the diagonal of $D$ has $F=1/N$ and uses no states. We make no claim that the stated cutoff is optimal.

\begin{main}[Layers]\label{thm:layers}
For any $d\ge2$ and any factorization $M=L_d\cdots L_1$ into compatible rectangular complex matrices,
\begin{equation}\label{eq:layers}
 \boxed{\displaystyle
 \left(\prod_{i=1}^d\nnz L_i\right)^{1/d}
 \ \ge\ FJ\,N^{(1+\sqrt{1+(d-1)^2})/d}.}
\end{equation}
This holds for every $F\in[0,1]$.
\end{main}

The total number of wires is at least $d$ times the right side by the arithmetic--geometric mean inequality. The exponent and geometric mean in the exact case come from Obuchi and Ye \cite{Obuchi,Ye}. The issue here is the linear dependence on overlap even with arbitrary cancellation among paths.

\subsection{Relation to exact bounds and strategy}

The exact-target theorem of \citet[Theorem~1.2]{FFT} already allows feedback, arbitrary batch size, different groups, global mixing and both corrections in joint closure. Tomar \cite[Lemma~5.3 and Theorem~5.4]{Tomar} gives a related test for products of nonsingular two-by-two matrices with no zero entries. Small dense errors generally escape the correction budgets alone. For rank at most $r$ and support at most $S$ the closure of their sums has dimension at most $2nr+S$, by factoring the rank term and taking a finite union over supports. The budgets in \eqref{eq:border} make this less than $n^2$ for large $N$. This observation distinguishes the sets of errors. It gives no lower bound by itself.

The proof uses the rectangle and triangle tensors of \cite[\S\S2--3]{FFT}. A rank correction can be annihilated by projecting the columns of a list. For an exact direct sum one can then separate the projected blocks by rescaling them. A dense error can leave entries in both directions between blocks, so that one of the two sets of entries grows in this rescaling. Instead we keep a single projection and pair the list with a second list containing a Fourier transform on the block index. The desired part of the pairing has the scale of the entire batch. The relative cost of the subtracted part depends only on $N$.

Two other steps make this comparison uniform. First, we need a lower bound for the mixed target that tolerates a fixed error as the batch grows. The two character relations in Section~\ref{sec:mixed} admit one decoding rule in each direction, even though one group law depends on the other relation. Second, we need to use all the block accuracies. A signal on block $j$ uses about $2^{32}/f_j$ copies. Packing the signals block by block gives the factor $F$.

Sections~\ref{sec:prices}--\ref{sec:pack} treat mixed batches and Section~\ref{sec:layers} treats layers. Sections~\ref{sec:boundary}--\ref{sec:code} supply the boundary and subgroup arguments. The gate result gives no assertion for sign agreement alone, nonlinear circuits or unequal transform lengths.

\section{Prices and complementary inputs}\label{sec:prices}

\subsection{Rules from arithmetic tensor geometry}
Fix a Euclidean space $\R^k$ with $k\ge1$. A tensor has one or more legs placed at finitely many sites, with colocated legs grouped. A restriction applies a linear map at each site. Products group the factors site by site. A direct sum uses separate blocks at every site. Write
\[
 \gauss(\psi)=\sqrt{2\pi}\,\E\psi(g),\qquad g\sim\mathcal N(0,I_k),\qquad
 \Delta(S)=\gauss\bigl(g\mapsto\max_{x\in S} x\cdot g\bigr)
\]
for a finite nonempty set $S$. In the plane $\Delta(S)$ is half the perimeter of the convex hull, with a segment counted twice in the perimeter.

Use ordinary compatible spectral systems $H$ over $\C$ on the whole Euclidean space as in \citet[\S\S3--4 and Appendix~A]{ATG}. We recall the properties we use. On sites $S$ of positive diameter there is a spectral point $\phi_{H,S}$ with
\[
 H(Z)=\Delta(S)\log\phi_{H,S}(Z).
\]
The point is multiplicative on products, additive on direct sums, monotone under restrictions and normalized to one on a nonzero simple tensor. Thus it is subadditive on ordinary sums of the same format. Set $H(0)=-\infty$ and $\phi_{H,S}(0)=0$. At a single site all nonzero tensors have price zero. Inserting trivial legs preserves $H$, so prices add before contracting any legs at common sites. A shared label of size $a$ on sites $S$ is the tensor $\sum_{i=1}^a\bigotimes_{x\in S} e_i$. It has price $\Delta(S)\log a$ by the flat diagonal law \cite[Theorem~4.2]{ATG}. A two-site label is called a wire. At two distinct sites the spectral point is matrix rank, by reduction to a diagonal under invertible row and column operations. For a fixed placement let
\begin{equation}\label{eq:price}
 P(Z)=\sup_H H(Z),\qquad
 P\Big(\sum_{i=1}^a Z_i\Big)\le \max_i P(Z_i)+\Delta(S)\log a .
\end{equation}
Prices of nonzero tensors are finite, for instance by gathering the legs at one site along wires. We use products in individual systems before taking a supremum. In particular $P(Z^{\otimes a})=aP(Z)$.

Every system is dominated by a system homogeneous of degree one in the positions, by taking the limit along dilations \cite[\S4, p.~10]{ATG}. In such a system the price of a fixed nonzero tensor is subadditive in the list of positions by joint convexity. At fixed sites in a fixed format, the sublevel sets of every spectral point are Zariski closed \cite[Corollary~2.4 and \S3]{CHNVZ}.

\subsection{A criterion for small errors}

Let the $i$th leg, or port, have alphabet $A_i$ and position $x_i$, $1\le i\le a$. Positions may coincide. Write $r_i=\log |A_i|$ and $S=\{x_i\}$. Let $Y$ be the indicator tensor, called the tile, of a nonempty set $\mathcal Y\subseteq\prod_i A_i$. Suppose there is a second set $\mathcal Q$ on these same ports. For each generic direction $g$ choose a set of inputs $I(g)$ so that
\begin{equation}\label{eq:read}
 \mathcal Y\longrightarrow\prod_{i\in I(g)} A_i,\qquad
 \mathcal Q\longrightarrow\prod_{i\notin I(g)} A_i
 \quad\text{are both bijective under projection.}
\end{equation}
Here $I(g)$ is constant on each chamber cut out by a fixed finite set of linear hyperplanes through zero. We use the indicator of $\mathcal Q$ as a check. Both the tile and its check are fixed across chambers. Define
\begin{equation}\label{eq:flux}
 w=\gauss\Big(g\mapsto\sum_{i\in I(g)} r_i x_i\cdot g\Big),\qquad
 h_2(z)=-z\log z-(1-z)\log(1-z)
\end{equation}
with $0\log 0=0$. For the degree-one integrands defining $w$ and $\Delta(S)$ we can equivalently integrate on the sphere with the measure of \cite[\S7]{ATG}.

\begin{lemma}[Complementary inputs]\label{lem:boundary}
Suppose \eqref{eq:read} holds. Let $T$ be the length of a tree spanning $S$. If $Y=Z+R$, $\norm R\le\eps\norm Y$ and $\log(1+3\eps)<\ell<1/2$, then
\begin{equation}\label{eq:bound}
 (1-\ell)\big(w-P(Z)\big)
 \le \ell\,[P(R)-w]_+ + T h_2(\ell),
\end{equation}
where the positive part is zero for $R=0$.
\end{lemma}

Section~\ref{sec:boundary} proves the lemma by adapting the boundary construction of \cite[\S\S7--8]{ATG}, \cite[Lemma~3]{Wang} and \cite[Appendix~A]{Zhan}. The importance of \eqref{eq:read} is that the chosen ports can skip an early position in projection order. The tile inputs and check inputs can also carry different numbers of bits. No reading condition is imposed on $Z$.

\subsection{Subgroup tensors}

For finite abelian groups $A_i$ and a subgroup $C\le\prod_i A_i$ let $Y_C$ be its indicator. For any nonzero tensors of the same format set
$f(X,Y)=|\ip{Y}{X}|^2/(\norm X^2\norm Y^2)$, and assign zero if $X=0$. Order the coordinates by decreasing $x_i\cdot g$, breaking ties by index. Write $S_i(g)$ for the predecessors of $i$ and $\pi_U$ for coordinate projection. Put
\begin{equation}\label{eq:codeprice}
 H_C=\gauss\Big(g\mapsto\sum_i(x_i\cdot g)
 \log\frac{|\pi_{S_i(g)\cup\{i\}}C|}{|\pi_{S_i(g)} C|}\Big).
\end{equation}
This is the common value $H(Y_C)$ by \cite[Theorem~A.1 and Proposition~A.5]{ATG}. Equivalently it is the Gaussian integral of logarithmic cut ranks in that theorem.

\begin{main}[Finite overlap]\label{thm:code}
For every such placement and $f_C=f(X,Y_C)>0$,
\[
 \boxed{\displaystyle P(X)+\Delta(S)\log(1/f_C)\ \ge\ H_C .}
\]
The same assertion holds after translating the code or applying local unitaries to the target.
\end{main}

For products of shared labels the penalty appears in \cite[Theorem~8.3]{ATG}. Wang \cite[Theorem~2 and \S\S3--4]{Wang} gives the corresponding argument for half-rate linear MDS codes on a regular simplex. Zhan \cite[Lemma~2.1]{Zhan} considers four-party additive codes for which every pair is free and determines the word. The repeated pair in a copied Fourier transform fails this condition. We will use a fixed decomposition of cyclic symbols into digits to obtain \eqref{eq:read} for general abelian subgroups. Diao \cite[Theorem~A]{Diao} treats exact prices even for nonabelian group codes. Cao \cite[Theorem~4.1]{Cao} gives wire bounds under modular comparison and a single-cut estimate with grid and divisibility conditions. The support-entropy bound of Zhu and Ren \cite[Theorem~5.1]{ZR} over a prime field uses the uniform law on the nonzero support. An arbitrarily small perturbation of an indicator can give full support and make all those cut mutual informations zero.

\section{A Fourier transform on the block index}\label{sec:mixed}

Take a rectangle of height $L>0$ and width $W>0$ centered at the origin. The corners in order are upper left, upper right, lower left and lower right. Write
\[
 \Delta=L+W,\qquad \delta=\tfrac12(L+\sqrt{L^2+W^2}),\qquad
 e=2\delta/\Delta .
\]
The triangle joining either vertical side to the center has semiperimeter $\delta$. For a matrix $X$ define
\[
 \Copy(X)=\sum_{i,j} X_{ij}\,e_i\otimes e_j\otimes e_i\otimes e_j,\qquad
 \Phi_H(X)=2^{H(\Copy(X))/\Delta},\qquad
 \Phi(X)=\sup_H\Phi_H(X).
\]
The rectangle and its orientation are understood. Copying preserves Frobenius norms and inner products. A monomial row or column map lifts to a permutation on both copies of the index and a diagonal factor on one. Deleting indices also lifts to local maps.

Every $h$-by-$h$ matrix satisfies
\begin{equation}\label{eq:supplier}
 P(\Copy(X))\le 2\delta\log h,\qquad \Phi(X)\le h^e .
\end{equation}
Indeed supply the row and column labels on the respective triangles, then apply the functional with entries $X_{ij}$ at the center \cite[(2.4)]{FFT}.

\subsection{Two coupled relations}

Use $b$ blocks of order $q$ for now, with $h=bq$. Let $D$ again denote the direct sum of their unitary transforms. Let $F_b$ be the unitary cyclic transform of order $b$, and put
\begin{equation}\label{eq:mixer}
 B=F_b\otimes I_q,\qquad
 Y=\begin{pmatrix}0&DB\\ DB&0\end{pmatrix}.
\end{equation}
The column labels $y\in\{1,\ldots,q\}$ may stand for different group elements in different blocks. Choose symmetric nondegenerate bicharacters $\chi_j$ by cyclic decomposition, absorbing inversions and relabelings into coordinates. After relabeling the rows within each block,
\begin{equation}\label{eq:entry}
 (DB)_{(j,x),(k,y)}
 = h^{-1/2}\chi_b(j,k)\,\chi_j(x,\pi_j(y)),
\end{equation}
where $\pi_j$ is a bijection onto group $G_j$, and $\chi_b$ is the standard cyclic bicharacter. This formula keeps the input ordering of the mixer fixed. For the two transformed row ports below, we also encode elements of $G_j$ by $q$ fixed labels via $\pi_j$. We write the elements themselves when performing group operations.

Interchanging the column halves of $Y$ exposes a shared binary label at the four corners. Consider first the copied $DB$. On the upper and lower right copies of $k$ apply the conjugate and forward normalized character matrices, respectively. On the two left copies of $x$ use the same choices for $G_j$, controlled at each corner by the local $j$. Summing $k$ and $x$ by character orthogonality gives $h^{-1/2}$ times the indicator of
\begin{equation}\label{eq:pair}
 \begin{aligned}
  &(j,s,j,r), &&s-r=j\quad\text{in }\Z/b\Z,\\
  &(u,y,v,y), &&u-_{j}v=\pi_j(y)\quad\text{in }G_j .
 \end{aligned}
\end{equation}
For example the normalized sum on the left is $q^{-1}\sum_x\chi_j(x,\pi_j(y)-u+v)$. All changes are local unitaries. For $\Copy(D)$ alone the first line becomes a repetition of $j$ and the scalar becomes $q^{-1/2}$.

For each difference relation take the first two ports in decreasing projection order, skipping the second occurrence of a repeated symbol if necessary. Every pair except the repeated pair gives arbitrary inputs with exactly one completion. For a check use the analogous difference relation in a cyclic group of the same size with the \emph{opposite} side repeated. The complementary pair can never be its repeated pair. Use fixed bijections to label alphabets by cyclic residues in the checks. The second tile relation depends on $j$, but its check is independent of $j$. For any assignment of the selected labels, the first pair recovers $j$, including when the pair is $(s,r)$. This fixes both the group law and the labeling used to decode the second pair. Thus the joint projection is bijective. The product check needs no such control. A repeated label takes the highest port as input with a zero-sum check on its alphabet, viewed cyclically. This includes the extra bit of $Y$. Figure~\ref{fig:reading} shows one choice.

\begin{figure}[!htb]
\centering
\input{figures/reading.tex}
\caption{Inputs in a direction for which the two left corners come first. Filled circles are inputs. On the left, the second $j$ is skipped, and $j,s$ determine $r$. On the right, $u,v$ already determine $y$ using the recovered $j$. The checks take all the open circles as inputs. The two rectangles show different ports at the same four locations.}
\label{fig:reading}
\end{figure}

There is a further obstacle to applying the shared-label theorem of \cite[Theorem~8.3]{ATG} directly. Even for one transform of order $q>1$, the second relation in \eqref{eq:pair} with $j$ fixed cannot be converted into a product of shared labels by local unitaries. In units of $\log q$, the four one-versus-three log ranks are all one, while the three two-versus-two log ranks are $1,2,2$. Indeed the cut across the repeated pair has $q$ disjoint nonzero rows and each other balanced cut gives a permutation matrix. For a shared label on two, three or four sites, the corresponding sum over balanced cuts is respectively $2,3,3$ per bit, at most the sum $2,3,4$ over singleton cuts. Log ranks add on products, whereas the copied transform has $5>4$.

\subsection{The price forced by the two readings}

To compute \eqref{eq:flux} for one difference relation, set $a=L|g_2|$ and $c=W|g_1|$. If $a\ge c$, the two leading projections sum to $a$. For $c>a$, the selected sum is $a$ when the repeated side leads and $c$ otherwise. Averaging over signs gives $(a+\max(a,c))/2$. Since
$2\max(|x|,|y|)=|x+y|+|x-y|$, its normalized Gaussian integral is $L+\sqrt{L^2+W^2}=2\delta$. A repeated label contributes $\Delta$ per bit. Consequently Lemma~\ref{lem:boundary} applies to the copied targets with
\begin{equation}\label{eq:weights}
 w_D=\Delta\log b+2\delta\log q,\qquad
 w_Y=\Delta+2\delta\log h .
\end{equation}
More precisely, for a matrix $X$ approximating either target, apply the same local transformations and scalar normalization to target, approximant and residual. The relative error and prices are unchanged, so $P(Z)$ in \eqref{eq:bound} becomes $P(\Copy(X))$.

\begin{corollary}\label{cor:mixed}
Set $q=N$, $W=1$, $L=3/\sqrt m$. For $N$ sufficiently large, independently of $b$,
\[
 \norm{X-Y}\le 2^{-15}\sqrt{2h}
 \quad\Longrightarrow\quad \Phi(X)\ge 1.97\,h^e.
\]
\end{corollary}
\begin{proof}
The target $Y$ is unitary. By \eqref{eq:supplier} the residual price is at most $2\delta\log(2h)$, just $2\delta-\Delta$ above $w_Y$. For the unmixed $D$ the same estimate would allow an excess of $(2\delta-\Delta)\log b$, unbounded as $b$ increases. A tree on the four corners has length $1+2L$. Take $\ell=2^{-10}$, so that $\log(1+3\cdot 2^{-15})<\ell$ and $h_2(\ell)<0.012$. The bound on $w_Y-P(\Copy(X))$ from \eqref{eq:bound} is at most
\[
 \frac{\ell(2\delta-\Delta)+(1+2L)h_2(\ell)}{1-\ell}<0.02
\]
for large $N$. Since $2\cdot 2^{-0.02/\Delta}>1.97$, the claim follows.
\end{proof}

\section{A test after one global projection}\label{sec:projection}

Continue with $W=1$, $L=3/\sqrt m$, $h=bN$. Use the notation
\[
 p=L/\delta,\qquad \nu=2^{-64},\qquad t=2^{-16}.
\]
For a matrix $U$ with columns $u_i$ form the list tensor $\List(U)=\sum_i u_i\otimes e_i\otimes e_i$. Place its vector leg at the center and the two label legs on the left or the right vertical side. Write $V_{H,-}(U)$ and $V_{H,+}(U)$ for $2^{H(\List(U))/\delta}$ with the two respective placements. Either value is at most the number of columns, by a shared label. Contracting two such lists at the center by the bilinear pairing gives
\begin{equation}\label{eq:pairing}
 \Phi_H(U^{\tr}U')\le
 \big(V_{H,-}(U)V_{H,+}(U')\big)^{\delta/\Delta}.
\end{equation}
The bilinear pairing accounts for the plain transpose. We need no reflection symmetry of $H$.

\begin{proposition}[Projected list]\label{prop:test}
Suppose $\norm{A-D}\le t\sqrt h$. For every orthogonal projection $P_0$ of rank at least $(1-\nu)h$,
\begin{equation}\label{eq:test}
 \sup_H V_{H,-}\big(P_0[I_h,A^{\tr}]\big)>1.8h
\end{equation}
for all sufficiently large $N$, uniformly in $b$.
\end{proposition}

\begin{proof}
Put $R=P_0^{\tr}$. This is again an orthogonal projection, since it is the conjugate of $P_0$. Pair the list on the left of \eqref{eq:test} with $[B,DB]$. This changes the test of \cite[Lemma~3.1]{FFT} by mixing across all $b$ blocks. For a different use of a modified pairing see \cite[Lemma~5.3]{Tomar}. The resulting matrix and the matrix obtained by subtracting $B$ in its upper left corner, then scaling the bottom rows by $t$ and the left columns by $1/t$, are
\begin{equation}\label{eq:tested}
 \begin{pmatrix}RB & RDB\\ ARB & ARDB\end{pmatrix}
 \ \longmapsto\
 X=\begin{pmatrix}(R-I)B/t & RDB\\ ARB & tARDB\end{pmatrix}.
\end{equation}
The final scalings are invertible local maps on the copied indices. The four block errors from $Y$ of \eqref{eq:mixer}, divided by $\sqrt h$, are at most
\[
 \begin{pmatrix}
 \sqrt\nu/t & \sqrt\nu\\
 t+\sqrt\nu & t(1+t)
 \end{pmatrix}.
\]
Indeed $\norm{R-I}\le\sqrt{\nu h}$, $B,D$ are unitary, and
$AR-D=(A-D)R+D(R-I)$. The last block uses $\norm A\le(1+t)\sqrt h$. The sum of the squares of the four bounds is less than $2\cdot 2^{-30}$. The fixed positive $t$ controls the upper left error while suppressing the unknown lower right block. Taking $t$ to zero at a fixed projection could make the first error unbounded.

Up to permutations, $B$ is a direct sum of $N$ transforms of order $b$. By \eqref{eq:supplier} and direct-sum additivity,
$\Phi_H(B)\le Nb^e=N^{1-e}h^e$. Padding with zeros does not change this value. Thus \eqref{eq:pairing} and subadditivity imply
\[
 \Phi_H(X)\le
 \big(2h V_{H,-}(P_0[I_h,A^\tr])\big)^{\delta/\Delta}
       +N^{1-e}h^e .
\]
The transform $B$ is used only in the test, with its subtraction charged here. Corollary~\ref{cor:mixed} now gives, for large $N$,
\[
 \frac{\sup_H V_{H,-}(P_0[I_h,A^\tr])}{h}
 \ge \frac{(1.97-N^{1-e})^{2/e}}2
 \ \longrightarrow\
 \frac{(1.97-2^{-9/2})^2}{2}>1.8 .
\]
We used $m(e-1)=9/((1+L)(1+\sqrt{1+L^2}))\to9/2$. The powers of $h$ cancel exactly.
\end{proof}

One can alternatively normalize the blocks in symmetric character coordinates and subtract both ideal diagonal blocks as in \cite[Lemma~3.1]{FFT}. To see the invariance, a change $A\mapsto U A V$ by permutations replaces $P_0$ by $V^\tr P_0 V$. The new projected list is the old one multiplied on the left by $V^\tr$ and on the right by $\diag(V,U^\tr)$. In these coordinates $D^2$ permutes rows, so $\diag(B,D^2 B)$ costs at most $2N^{1-e}h^e$ in rectangle value. The new error, without reciprocal scaling, is
\[
 \begin{pmatrix}R-I\\AR-D\end{pmatrix}[B,DB].
\]
Its squared norm divided by $2h$ is at most $\nu+(t+\sqrt\nu)^2$ since $[B,DB][B,DB]^*=2I$. Choosing $\ell=2^{-12}$ in Corollary~\ref{cor:mixed} gives $1.99$ in place of $1.97$ for large $N$, as $h_2(2^{-12})<0.0033$. The limiting bound becomes $(1.99-2\cdot 2^{-9/2})^2/2>1.8$. The one-corner subtraction in \eqref{eq:tested} needs no normalization of $D^2$.

\begin{lemma}[Simultaneous quotient]\label{lem:quot}
Let $U$ have $h$ rows and belong to the Zariski closure of sums of rank at most $r<h$ and support size at most $S$, with $r$ an integer. There exists one orthogonal projection $P_0$ of rank $h-r$ such that
\begin{equation}\label{eq:upper}
 \sup_H V_{H,-}(P_0 U)\le h(S/h)^p .
\end{equation}
\end{lemma}
\begin{proof}
We use the incidence argument of \cite[Lemma~3.2]{FFT} before any separation into blocks. For an actual sum choose $h-r$ independent row functionals killing the rank term and arrange them as a matrix $Q$. Row $i$ of the sparse term, of support size $s_i>0$, contributes to $QU$ a matrix with fixed vector factor $Qe_i$ and $s_i$ occupied columns. A wire of dimension $s_i$ and length $L$ on the left side supplies its list, using a local map for the coefficients. The contribution to $V_{H,-}$ is at most $s_i^p$. Zero rows contribute zero. As $0<p<1$, subadditivity and concavity give $V_{H,-}(QU)\le h(S/h)^p$ for every $H$ with the same $Q$.

On a standard chart of the Grassmannian of $(h-r)$-planes in $(\C^h)^*$, a basis matrix $Q$ varies regularly. Each inequality on $V_{H,-}(QU)$ is closed in the plane and $U$ by \cite[Corollary~2.4 and \S3]{CHNVZ}. The inequalities agree on overlaps by invariance under basis changes. Intersect over all systems \emph{before} projecting onto matrix space. This arbitrary intersection is closed and contains a point over every actual sum by the common choice of $Q$. The Grassmannian is projective, so the image is closed. Hence a simultaneous $Q$ also exists at the limit. Now take $P_0$ to be orthogonal projection onto $(\ker Q)^\perp$. In fact $P_0=Q^*(QQ^*)^{-1}Q$ factors through $Q$, giving \eqref{eq:upper} by restriction at the vector leg.
\end{proof}

In particular the system witnessing \eqref{eq:test} may depend on $P_0$. Orthogonality is imposed only after the algebraic incidence has supplied a quotient.

\section{Unequal accuracies and the number of states}\label{sec:pack}

Return to the original $J$ blocks, and suppose $F>0$. We reduce a range of block accuracies to one small relative error. A single cutoff on $f_j$ can lose an unbounded factor. For example, with $2^i$ blocks of accuracy $2^{-i}$ for $0\le i\le k$, $\sum_j f_j=k+1$, whereas any threshold times the number of blocks above or at the threshold is at most two.

\begin{lemma}[Packing copies]\label{lem:pack}
Let $K=\lceil 2^{34}/F\rceil$. There exist $b\ge2^{-34}KFJ$ signals of length $N$, with ideal direct sum $D'$ of corresponding transforms selected with repetition from the original blocks, and matrices $U_l,V_l$ such that for $h=bN$
\begin{equation}\label{eq:packed}
 A=\sum_{l=1}^K U_l M V_l,\qquad \norm{A-D'}\le 2^{-16}\sqrt h .
\end{equation}
Each $U_l$ is $h$-by-$n$ with at most one nonzero per column. Each $V_l$ is $n$-by-$h$ with at most one nonzero per row.
\end{lemma}
\begin{proof}
Let $\lambda_j=\ip{H_j}{M_{jj}}/N$. For a positive $f_j$, $\norm{M_j}^2/|\lambda_j|^2=N/f_j$. Work in symmetric character coordinates, undoing the fixed row and column permutations in the maps of \eqref{eq:packed}. Within a diagonal block shift the two indices by a uniform independent pair $(a,c)\in G_j^2$ and multiply the shifted entry by the ratio
\[
 \frac{H_j(x,y)}{H_j(x+a,y+c)}
 =\overline{\chi_j(x,c)\chi_j(a,y)\chi_j(a,c)}.
\]
The changes are monomial input and output unitaries. For the Walsh case this is the random translation of Alman and Williams, displayed in \cite[Eq.~(11)]{CQW} for the entry-error criterion. Since $|H_j(x,y)|^2=1/N$, uniform averaging gives the diagonal block mean $\lambda_j H_j$. Use independent choices for each block and copy. Also multiply the input and output of each block by the same independent random sign per block and copy. This kills every off-diagonal mean while preserving the diagonal.

For each $j$ with $f_j>0$ set $k_j=\lceil 2^{32}/f_j\rceil$. Partition the $K$ copy positions into $\lfloor K/k_j\rfloor$ disjoint sets of $k_j$ positions and an unused remainder, separately for each $j$. Each full set gets a distinct $N$-coordinate input signal, used at that block of every copy in its set. Give unused blocks zero input and disregard their outputs. See Figure~\ref{fig:packing}. The number of signals satisfies
\begin{equation}\label{eq:count}
 2^{-34}KFJ\le \frac{KFJ}{2^{32}+1}-J
 \le b=\sum_{j:f_j>0}\lfloor K/k_j\rfloor\le \frac{KFJ}{2^{32}} .
\end{equation}
The count uses $2^{32}/f_j\le k_j\le(2^{32}+1)/f_j$ and $KF\ge2^{34}$. For each signal take the average of its transformed outputs divided by $\lambda_j$.

\begin{figure}[!htb]
\centering
\input{figures/packing.tex}
\caption{An allocation with ten copies and illustrative averaging lengths $2,3,4$. Each labeled segment carries one distinct signal on the marked copies of its block. Gray cells are unused. In copy 5 the three active inputs are $a_3,b_2,c_2$, so each original matrix entry can reach at most one new entry in that copy.}
\label{fig:packing}
\end{figure}

Before averaging, each divided output has mean the ideal row of squared norm $N$. Its own squared norm is at most $N/f_j$ since active inputs in a copy use distinct signals. Independence across copies bounds the expected squared error of the average by
\[
 \frac{N(1/f_j-1)}{k_j}\le 2^{-32}N .
\]
Sum over outputs and fix a realization attaining the bound. No independence across outputs is needed. The input assignments and output averages have precisely the support restrictions claimed. These averages will act on matrices after time expansion, so the circuit model still charges binary states and allows only single-term readout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gate}]
Take $d=\lceil\sqrt m/10\rceil$ time coordinates. Before packing, \cite[Lemma~3.3]{FFT} puts $I_d\otimes T$, for $T\in\CP_s(n)$, in the closure of rank at most $s$ plus at most $d2^{d-1}$ nonzero entries per row. The lemma uses exactly our binary model and readout. Replacing a triangular time shift by a nilpotent shift differing by rank one costs one rank per state and truncates the input tree at $d-1$ state expansions.

Writing $r_0,S_0$ for the floors of the two budgets in \eqref{eq:border}, repeat both corrections $d$ times. For an actual sum, adding the fixed repeated corrections to the time expansion preserves its closure implication by translation. By continuity of $M\mapsto I_d\otimes M$, the inverse image of the rank-plus-sparse closure contains the entire joint closure. The budgets are
\begin{equation}\label{eq:time}
 r_1=s+d r_0,\qquad S_1=dn\,d2^{d-1}+dS_0 .
\end{equation}
This is the closure argument of \cite[\S3.4]{FFT}. Fix the maps from Lemma~\ref{lem:pack} at the limiting $M$. Apply the single linear map
\[
 Z\longmapsto\sum_{l=1}^K (I_d\otimes U_l)\, Z\, (I_d\otimes V_l).
\]
It sends $I_d\otimes M$ to $I_d\otimes A$. Each summand takes a single supported entry to at most one entry. Both budgets grow by at most a factor $K$, also at the border. 

Put $h'=dh$. Transpose and adjoin the identity to get the list
$[I_{h'},(I_d\otimes A)^\tr]$. This affine operation gives budgets
\begin{align}
 r&=K r_1\le Ks+\nu h'/4,\label{eq:last-rank}\\
 S&=h'+K S_1\le h'\left[1+2^{34}\big(d2^{d-1}/F+2^{\sqrt m/8}\big)\right].\label{eq:last-support}
\end{align}
Indeed $h\ge2^{-34}KFn$ and $2^{34-100}=\nu/4$. Suppose $Ks\le\nu h'/2$. By Lemma~\ref{lem:quot} there is an orthogonal projection of rank at least $(1-\nu)h'$ with projected value at most $h'(S/h')^p$ in every system. But $p\sqrt m\to6$ and $1/F\le 2^{\sqrt m/32}$, so uniformly
\[
 \limsup_{N\to\infty}(S/h')^p
 \le 2^{6(1/10+1/32)}<1.73.
\]
The sparse correction contributes the smaller exponent $1/8$. Repetition preserves relative error, so Proposition~\ref{prop:test} applied to all $db$ blocks at once gives a value above $1.8h'$ in some system, a contradiction. Therefore
\[
 s>\frac{\nu dh}{2K}\ge\frac{2^{-98}}{20}Fn\sqrt m
 \ge 2^{-104}Fn\sqrt m .\qedhere
\]
\end{proof}

\section{Products of layers and a shorter comparison}\label{sec:layers}

\subsection{Restricting to words of one type}

For the rectangle estimate in this subsection allow block orders $q_j$ to differ. Use \eqref{eq:cos} with $q_j$ in place of $N$ for row $j$, still including all columns.

\begin{proposition}\label{prop:types}
For every $L,W>0$,
\begin{equation}\label{eq:types}
 \Phi(M)\ge\sum_j f_j q_j^e .
\end{equation}
In particular, if $M=\sum_g M_g$ is a finite sum and $\theta=L/\Delta$, then
\begin{equation}\label{eq:supp}
 \sum_j f_j q_j^e\le
 \sum_g (\nnz M_g)^\theta(\rank M_g)^{1-\theta}.
\end{equation}
\end{proposition}

\begin{proof}
First consider $b$ identical blocks of order $q$. The copied ideal $I_b\otimes H_q$ is locally unitarily equivalent, up to scalar, to a subgroup indicator. This is the copied Fourier code of \cite[Appendix~A, p.~93]{ATG}, with an extra repeated block index. Explicitly, in \eqref{eq:pair} replace the first relation by the repetition of $j$, and use a common group and common labeling for all $j$. The two free positions of the difference relation are exactly the nonzero greedy increments in \eqref{eq:codeprice}. Its price with the repeated index is $w_D$ in \eqref{eq:weights}. Theorem~\ref{thm:code} and the isometry of copying yield
\begin{equation}\label{eq:same}
 \Phi(X)\ge f(X,I_b\otimes H_q)\, bq^e .
\end{equation}

Return to general blocks. If every $f_j$ vanishes there is nothing to prove. On positive-overlap rows divide by $\lambda_j=\ip{H_j}{M_{jj}}/q_j$. The resulting block row has squared norm $q_j/f_j$. Discard zero-overlap indices on both sides. For a positive integer $a$, prescribe counts $a_j$ on the retained indices with $\sum_j a_j=a$. In the $a$th tensor power retain on both sides just the block words of that type. Write
\[
 b=\frac{a!}{\prod_j a_j!},\qquad q=\prod_j q_j^{a_j},\qquad
 R=\prod_j f_j^{-a_j}.
\]
For each word, permute its factors into a fixed order on both row and column spaces. The $b$ ideal blocks are now identical transforms on the same product group. The actual restricted matrix $X$ has inner product $bq$ with that ideal, by multiplication of the diagonal inner products. Its squared norm is at most $bqR$, by multiplication of whole row norms followed by column deletion. Every operation lifts to a restriction of the copied tensor, since the row and column word are each available twice. Thus \eqref{eq:same} gives
\[
 \Phi(M)^a\ge \Phi(X)\ge bq^e/R .
\]
There are at most $(a+1)^J$ types and the sum of the rightmost quantities over all types is $(\sum_j f_jq_j^e)^a$. Taking $a$th roots as $a\to\infty$ with the original matrix fixed proves \eqref{eq:types}.

For the upper comparison use a homogeneous dominating system. At height zero the two-site rank is $\rank X$, and at width zero it is $\nnz X$ since the diagonal entries are indexed by pairs. Splitting the placement into these collapsed rectangles gives
\begin{equation}\label{eq:axes}
 \Phi_H(X)\le(\nnz X)^{L/\Delta}(\rank X)^{W/\Delta}
\end{equation}
in every system, by \cite[(2.3)]{FFT} and the domination in Section~\ref{sec:prices}. Subadditivity gives \eqref{eq:supp}, as in \cite[Theorem~S+]{Obuchi}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:layers}]
Set $L=1/d$, $W=1-1/d$. We give the argument from \cite[\S\S3--4]{Obuchi} and \cite[Fact~17.1(e), Lemma~17.4]{Ye} to make clear that it works separately in every system. Write $s_i=\nnz L_i$ and $s_*=\max_i s_i$. A zero layer gives the result immediately. Otherwise Obuchi's degree grouping, in the form of Ye's lemma for positive layer sizes, expresses $M$ as a sum of at most $(1+\log s_*)^{2(d-1)}$ matrices $T$, each satisfying
\[
  (\nnz T)(\rank T)^{d-1}\le 2^d\prod_i s_i .
\]
Indeed one groups the live nodes of each intermediate layer by the integer parts of the logarithms of their incoming and outgoing degrees. Fixing one class at each layer partitions the paths. If $c_i$ nodes are selected at layer $i$, the rank of the path sum is at most every $c_i$. A class with incoming degrees in $[2^{a_i},2^{a_i+1})$ gives $c_i2^{a_i}\le s_i$. At the last intermediate layer the corresponding outgoing exponent $b_{d-1}$ gives $c_{d-1}2^{b_{d-1}}\le s_d$. Counting paths backwards bounds the support by $c_{d-1}2^{b_{d-1}+1}\prod_{i<d}2^{a_i+1}$. Multiply by the rank bound $\prod_{i<d}c_i$ to get the assertion.

Apply this grouping to $M^{\otimes a}$ with layers $L_i^{\otimes a}$. By \eqref{eq:axes} and subadditivity,
\[
 \Phi_H(M)^a\le 2(1+a\log s_*)^{2(d-1)}
                         \left(\prod_i s_i\right)^{a/d}.
\]
This tensor-power removal of the overhead is credited by Obuchi to meteosimaji \cite{Power}. Take $a$th roots at fixed $d$, let $a$ grow, then take the supremum and apply \eqref{eq:types} with $q_j=N$. Here $e=(1+\sqrt{1+(d-1)^2})/d$.
\end{proof}

\subsection{Where a direct rank bound suffices}

For $J\le N^2$ there is a shortcut in the proof of Theorem~\ref{thm:gate}. Use the packing and time expansion from Section~\ref{sec:pack}, and take $X=I_d\otimes A$ of order $h'=dh$ before adjoining identity columns. Under the same small-state assumption $Ks\le\nu h'/2$, the rank and support budgets $r,S$ in \eqref{eq:last-rank}--\eqref{eq:last-support} are valid upper bounds. By \eqref{eq:count}, $\log h'\le 3m+o(m)$. Return to $W=1$ and $L=3/\sqrt m$. On an actual sum $U+V$ in these budgets use the split $(L,1)=(L,1/2)+(0,1/2)$ for $U$, as in \cite[Lemma~2.2, (2)]{CQW}. By homogeneous domination, \eqref{eq:supplier} and the rank reading, for nonzero $U$,
\[
 \log\frac{\Phi(U)}{h'}\le
 \frac{(\sqrt{1/4+L^2}-1/2)\log h'+\tfrac12\log(r/h')}{1+L}
 \le -5+o(1),
\]
since $\sqrt{1/4+L^2}-1/2\le L^2$. For nonzero $V$ use \eqref{eq:axes} to get
\[
 \log\frac{\Phi(V)}{h'}\le\frac{L}{1+L}\log(S/h')\le 0.39375+o(1) .
\]
Omit zero summands. By subadditivity and closed sublevels in each system the resulting upper bound on $\Phi(X)/h'$ is less than $1.35$ eventually, also at the border. But \eqref{eq:types} and \eqref{eq:error} give a lower bound $(1-2^{-32})N^{e-1}$ tending to $(1-2^{-32})2^{9/2}$. For unbounded $J$ the positive term proportional to $\log h'$ in the rank estimate escapes this comparison.

\subsection{A second choice of mixer}

One can also deduce the unrestricted gate result from \eqref{eq:types} without the conditional relation in \eqref{eq:pair}. Group the $b$ packed transforms by isomorphism class and align their character coordinates by permutations. Such permutations preserve the list test as shown after Proposition~\ref{prop:test}. If the $u$ multiplicities are $b_i$, use
$B_*=\bigoplus_i(F_{b_i}\otimes I_N)$.
The subtraction costs at most $N\sum_i b_i^e\le Nb^e$. After interchanging the column halves, the doubled ideal consists of two copies of the direct sum of product transforms of orders $h_i=Nb_i$. Apply this same permutation to the approximation. For an approximation $X_*$ of relative error $\eps$ to this target, \eqref{eq:types} and the rowwise line projection of \eqref{eq:error} yield
\[
 \Phi(X_*)\ge 2\sum_i h_i^e-2\eps^2 h^e
              \ge 2h^e(u^{1-e}-\eps^2).
\]
Indeed the loss for a row of order $h_i$ is at most $h_i^{e-1}$ times its squared error.

Uniformly in $b$, $\log u=o(m)$. By the classification of finite abelian groups the number of classes is at most $\prod_{p^\alpha\parallel N}\operatorname{part}(\alpha)$, where $\operatorname{part}$ counts partitions. Recording multiplicities of parts at most $\sqrt\alpha$ and listing the larger parts gives $\log\operatorname{part}(\alpha)=O(\sqrt\alpha\log(\alpha+1))$. For primes above a fixed $P$ use the composition bound $2^\alpha$, costing at most $m/\log P$ in total log count. For the finitely many smaller primes the total is $o(m)$. Let $P$ grow. As $e-1=O(1/m)$, this proves the required $1.97 h^e$ bound at $\eps\le2^{-15}$ for the replacement mixer. The single projection may still mix all classes. The argument for \eqref{eq:mixer} has the advantage of working directly with one cyclic transform across the entire batch.

\section{Proof of the complementary-input estimate}\label{sec:boundary}

We prove Lemma~\ref{lem:boundary}. The boundary sweep and random signs follow Wang \cite[\S3]{Wang} and Zhan \cite[Appendix~A]{Zhan}. We use the entropy accounting for correction positions from \cite[proof of Theorem~8.1]{ATG}. We spell out how a single check on all ports handles dependent relations and unequal rates.

\subsection{Inputs from the boundary-flux theorem}

In the terminology of \cite[\S7]{ATG}, a uniform bound on a placed tensor bounds its price after every nonexpansive map of its sites into a complete ordinary spectral space over $\C$. Such spaces carry compatible spectral functionals with binary wire prices equal to the distances. We use three facts from that paper.
\begin{enumerate}
\item Uniform bounds scale by $\lambda>0$ under $\lambda$-Lipschitz placements by rescaling the test space. They add under contractions of networks with each contracted pair colocated. For the latter, a nonexpansive map of the terminals extends to the internal points in a complete geodesic spectral extension \cite[\S7, before Lemma~7.1]{ATG}. A selector shared on a set of output sites costs at most the length of a tree spanning them, per bit.
\item For any $\eta>0$, there is a common product $\mathcal P$ of binary probe wires of total length $w_0$ such that $Z\otimes \mathcal P$ and $R\otimes \mathcal P$ have uniform bounds
\begin{equation}\label{eq:probe}
 P(Z)+w_0+\eta,\qquad P(R)+w_0+\eta ,
\end{equation}
respectively, omitting a zero term. This is \cite[Lemma~8.2 and the paragraph following it]{ATG}. One can multiply the two probe families since each additional wire costs at most its length in every nonexpansive image.
\item On a fixed finite terminal set, let a nonzero boundary tensor have entries $0,\pm1$ and $O(n_0)$ total leg bits at scale $n_0\to\infty$. In each of finitely many fixed direction chambers a set of input legs must project its support bijectively onto all input words. For an approximation with entrywise error $2^{-\omega(n_0)}$, any nonnegative uniform bound is at least the normalized integral of the input projections weighted by leg bits, less $o(n_0)$. This is \cite[Lemma~7.1, absolute-error case of Theorem~6.1]{ATG}. The modular $k$-flat required there exists by \cite[Theorem~5.8]{ATG}.
\end{enumerate}

\subsection{A fixed signed network}

Include the probes among the ports of the ideal tile $Y\otimes \mathcal P$. For each probe use equality at its two ports both for the tile and the check, with the higher port chosen as tile input. Take the tensor product of all the checks, and refine the chamber partition by the probe comparisons. Let $a$ now count all ports. Use $I=I(g)$ and $J'=I^c$ for the enlarged sets. The quantities
\[
 u=\sum_{i\in I}r_i,\qquad v=\sum_{i\in J'}r_i
\]
are the logs of the tile and check support sizes, respectively, by \eqref{eq:read}. Both are constant across chambers. The enlarged integral is $w+w_0$.

Use one lattice axis $e_i$ per port, even if positions coincide. Define $\pi:\R^a\to\R^k$ by $\pi(e_i)=x_i$. For each $o\in\{1,\ldots,s\}^a$ place a tile with port $i$ at $\pi(o+e_i)/s$. At each lattice point $y$ of the form $o+e_i$ place a whole check at $\pi(y)/s$. Its slot $i$ meets the tile at $y-e_i$ when present and is external otherwise. On each internal edge use an independent uniform permutation of the alphabet taking the check symbol to the tile symbol. Multiply by a random sign indexed by the check symbol, independent for every edge and symbol and independent of the permutations. Use the same choices for all readings and expansion terms.

For a direction $g$ order the tiles and checks by the increasing sum of their lattice coordinates in $J'$, processing checks first on ties. An edge from a tile output to a check input increases this sum by one. An edge from a check output to a tile input preserves it. Every word on the external $J'$ slots therefore yields a unique complete assignment, by the two bijections in \eqref{eq:read} and invertibility of every edge permutation. Its coefficient is a sign. This proves the simultaneous readings of the ideal boundary. In \eqref{eq:pair}, all the selected symbols of both relations are available when their tile is reached. Decoding first the control pair and then the other pair creates no further dependency between vertices. This is why we use a whole check even at a boundary vertex touched by just one of the relations.

Use $t=s^3$ disjoint replicas of the box and set $n_0=ts^{a-1}$, $V=ts^a=sn_0$. The number $M_0$ of checks per box is $s^a+O(s^{a-1})$ since their locations are a union of $a$ fixed translates of the box. Every port is external $M_0-s^a$ times per box. Thus the input bits total $A=tv(M_0-s^a)=O(n_0)$ and the total boundary bits are $t(u+v)(M_0-s^a)=O(n_0)$.

In one box the sum of incoming projections weighted by bits is
\[
 \frac1s\left(
 v\sum_{y\ {\rm check}}\pi(y)\cdot g
 -\sum_{o\ {\rm tile}}\sum_{i\in J'}r_i(\pi(o)+x_i)\cdot g\right).
\]
The terms involving $\pi(y)$ and $\pi(o)$ integrate to zero since $v$ is constant. The sum over all ports of $r_i x_i\cdot g$ also integrates to zero. Thus the negative sum over $J'$ gives the selected sum over $I$ after integration. Across replicas the boundary flux is exactly $n_0(w+w_0)$.

\subsection{Discarding terms with many errors}

Expand the $V$ tiles using $Y=Z+R$ with the probe factors unchanged. Keep terms containing at most $\ell V$ residual tiles. For a fixed expansion term let $B$ be its boundary tensor, $B_z$ its local tile and check tensors, and $d_e$ the internal edge dimensions. Then
\begin{equation}\label{eq:moment}
 \E\norm{B}^2=\frac{\prod_z\norm{B_z}^2}{\prod_e d_e}.
\end{equation}
Indeed in the squared norm we pair equal external words. Two internal assignments differing in any check-side symbol have zero cross expectation by the signs. For fixed check-side symbols the permutations make all tile-side symbols independent uniform variables. The tile averages supply their squared norms divided by the product of the edge dimensions. Summing over all check-side symbols, including external words, gives the check norms. This argument uses the joint tile tensor even when its coordinates are dependent.

For the ideal tensors the exponent of the quotient in \eqref{eq:moment} is
\[
 t\big(us^a+vM_0-(u+v)s^a\big)=A .
\]
Let $B_{\rm tail}$ denote the omitted sum. The triangle inequality for square-integrable random tensors gives
\[
 \big(\E\norm{B_{\rm tail}}^2\big)^{1/2}
 \le 2^{A/2}\sum_{j>\ell V}\binom Vj(1+\eps)^{V-j}\eps^j
 \le 2^{A/2-\ell V}(1+3\eps)^V
 =2^{-\omega(n_0)} .
\]
The second bound inserts $2^{j-\ell V}$, and the last uses $\ell>\log(1+3\eps)$ and $V/n_0=s$. Fix a realization attaining this bound in Frobenius norm and hence entrywise. Every realization has the ideal readings already proved.

\subsection{Summing at each center}

First fix, at each lattice center $o$, the number $j_o$ of residual tiles among its $t$ replicas. For this table the choices can be summed locally before contraction. At center $o$ there are $\binom t{j_o}$ choices. Here it is essential to charge the selector only on the original sites. In any nonexpansive image write $C_0$ for the common product of the $t$ probe tensors and $Z_\alpha$ for the remaining tensors on alternative $\alpha$, absorbing the fixed edge maps locally. Additivity on products and the sum bound \cite[(3.2)]{ATG} give
\[
 H\left(C_0\otimes\sum_\alpha Z_\alpha\right)
 \le \max_\alpha H(C_0\otimes Z_\alpha)+\frac Ts\log\binom{t}{j_o}.
\]
Indeed the probes factor out before the selector is applied. The selector can be supplied along the image of the original tree, even if some of its sites coincide. For each alternative the probes are still available in \eqref{eq:probe}. The bound at this center is at most
\[
 \frac1s\left((t-j_o)P(Z)+j_o P(R)+t(w_0+\eta)+Tt h_2(j_o/t)\right).
\]
All terms using a zero residual are omitted, with $0P(0)$ interpreted as zero. Checks cost zero at their single sites. For total residual fraction $\theta=\sum_o j_o/V\le\ell$, concavity of entropy and its increase up to $1/2$ give a uniform bound for the table of
\[
 n_0\big((1-\theta)P(Z)+\theta P(R)+w_0+\eta+T h_2(\ell)\big).
\]

All boundary points remain in a fixed bounded region with the probes fixed. Move each to within $\rho$ on a fixed finite mesh. This preserves the bases, entries and chamber assignments of the original legs. The wire bound for the move and the flux change are both $O(\rho n_0)$ by the bit count. On this mesh the selector for at most $(t+1)^{s^a}$ tables costs $O_\rho(s^a\log(t+1))=o(n_0)$ using any fixed mesh tree. The boundary-flux lower bound now applies to the retained sum. Divide by $n_0$, first let $s$ tend to infinity and then let $\rho$ decrease to zero. Cancel $w_0$ and send $\eta$ to zero. This gives
\[
 w\le\max_{0\le\theta\le\ell}\big((1-\theta)P(Z)+\theta P(R)\big)+T h_2(\ell).
\]
If $P(Z)<w$, the expression inside the maximum is at most
$w-(1-\ell)(w-P(Z))+\ell[P(R)-w]_+$. Otherwise \eqref{eq:bound} is immediate. This proves Lemma~\ref{lem:boundary}. Every box limit here is taken at fixed finite tensor format.

\section{Finite overlap for subgroup tensors}\label{sec:code}

\subsection{The same digit ports in every direction}

Factor each coordinate group into cyclic prime-power factors, keeping positions fixed, and order tied factors consecutively within their original coordinate. At a factor $A_i=\Z/p^\alpha\Z$ use $\alpha$ fixed base-$p$ digit ports, ignoring trivial factors. If all factors are trivial the theorem is immediate. In a given order let
\[
 p^k=\frac{|\pi_{S_i\cup\{i\}}C|}{|\pi_{S_i} C|}.
\]
For any feasible prefix the possible values at $i$ form a coset of the unique subgroup of order $p^k$. The bottom $\alpha-k$ digits are fixed and the top $k$ digits range freely. Selecting those top digits as inputs at each step gives a bijection onto all selected words, by successive decoding. This refines the order-dependent labels of \cite[Lemma~A.4]{ATG}. The decomposition is a permutation of basis labels and requires no assertion about digitwise addition.

Use the annihilator $C^\perp$ as check, in the standard dual cyclic coordinates. For $B$ a set of factors put $A_B=\prod_{i\in B}A_i$. Projection and cross-section duality \cite[\S II.G, p.~9]{Forney} gives
\[
 |\pi_B C^\perp|=|A_B|\,|\pi_{B^c}C|/|C| .
\]
Indeed the kernel of this projection on $C^\perp$ has size $|A_{B^c}|/|\pi_{B^c}C|$, while $|C^\perp|=|\prod_i A_i|/|C|$. Read the check factors in reverse order including ties. Taking consecutive ratios in this formula gives $p^{\alpha-k}$ at factor $i$. The check can therefore use the top $\alpha-k$ digits in its own labeling. Reverse the digit significance at the check once and for all. Its inputs are now exactly the complementary physical ports in every chamber. For field-linear codes the analogous left and right basis identity appears in \cite[Theorem~1]{Kiely}.

Thus \eqref{eq:read} holds, and the sum in \eqref{eq:flux} telescopes over colocated factors to \eqref{eq:codeprice}. On tensor powers take the corresponding products of these checks, bundling copies of each port. The same tree length $T$ works, and the integral at power $a$ is $aH_C$.

\subsection{Averaging over the code}

\begin{proof}[Proof of Theorem~\ref{thm:code}]
Use the averaging argument of \cite[\S8.3]{ATG} and \cite[\S4]{Wang}. Multiply basis entries by a uniformly random element of $C^\perp$ acting as a product of diagonal characters, then translate by an independent uniform codeword. The first expectation kills coefficients outside $C$. The second averages those on $C$. Hence the mean operator is orthogonal projection onto $\C Y_C$. These actions are local unitaries.

Fix $0<\eps$ small enough to choose $\log(1+3\eps)<\ell<1/2$. Rescale $X^{\otimes a}$ so that its projection onto the ideal line is $Y_C^{\otimes a}$. Apply the random operation independently on each factor. Each sample has squared norm $f_C^{-a}\norm{Y_C^{\otimes a}}^2$. For $K=\lceil\eps^{-2}f_C^{-a}\rceil$ independent samples, the average has expected squared relative error $(f_C^{-a}-1)/K\le\eps^2$. Fix a realization $Z$ with at most this error. By \eqref{eq:price},
\[
 P(Z)\le aP(X)+\Delta(S)\log K .
\]
Since $a^{-1}\log K\to\log(1/f_C)$, failure of the asserted inequality would make $aH_C-P(Z)$ grow at least linearly in $a$. For $R=Y_C^{\otimes a}-Z$, the sum bound and the common price $H_C$ give $P(R)\le aH_C+\Delta(S)$. Lemma~\ref{lem:boundary} would imply
\[
 (1-\ell)(aH_C-P(Z))\le\ell\Delta(S)+T h_2(\ell),
\]
a contradiction. Applying the inverse local unitaries to both arguments handles transformed targets, including cosets.
\end{proof}

\begin{corollary}[Coherent sums]\label{cor:branches}
Suppose $X$ is a sum of $K$ tensors on $S$, each obtained by local restrictions of wire products of total price at most $B$. The wire collections may differ among summands. For $f_C>0$,
\[
 B+\Delta(S)\log(K/f_C)\ge H_C .
\]
\end{corollary}
\begin{proof}
Each summand has price at most $B$ in every system. Apply \eqref{eq:price} and Theorem~\ref{thm:code}.
\end{proof}

This gives a finite-fidelity state comparison in the setting of the shared-label and exact subgroup bounds of Rao \cite[Theorem~2(i),(iv)]{Rao}. The branches can have arbitrary coefficients. If they share the same wire capacities, an elementary argument also suffices. At a cut of log capacity $c$, the sum has rank at most $K2^c$. The subgroup flattening of rank $r$ has equal nonzero singular values, by its decomposition into disjoint all-ones coset blocks of the same size. Projection onto the column space of the sum gives $f_C\le K2^c/r$. Integrating $\log r\le c+\log(K/f_C)$ on nontrivial cuts using \cite[(A.1)]{ATG} gives the same inequality. The mass of those cuts is $\Delta(S)$ by Gaussian symmetry, since their thresholds span the range of the projected sites and the factor in the cut integral is $\sqrt{2\pi}/2$. Each wire contributes at most its price. If capacities vary by branch, integrating the largest capacity at each cut can exceed the largest individual budget. Corollary~\ref{cor:branches} still applies in that case.

\section*{Contributions}
Mark Gladden directed the research and takes responsibility for the manuscript. AI tools contributed to the mathematical derivations, criticism of the arguments, literature review, computations and preparation of the text and figures. The results are justified by written proofs.

\small
\setlength{\bibsep}{5pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}

%% file: figures/reading.tex
\begin{tikzpicture}[x=1cm,y=1cm,
   chosen/.style={circle,draw=deepblue,fill=deepblue,text=white,inner sep=0pt,minimum size=6.2mm},
   rest/.style={circle,draw=deepblue,line width=.8pt,fill=white,inner sep=0pt,minimum size=6.2mm},
   ord/.style={font=\scriptsize,text=ochre}]
\foreach \x in {0,7.35}{
  \draw[deepblue!65,line width=.7pt] (\x,0) rectangle ++(3.55,1.65);
  \node[ord] at (\x-.54,1.65) {1};
  \node[ord] at (\x-.54,0) {2};
  \node[ord] at (\x+4.09,1.65) {3};
  \node[ord] at (\x+4.09,0) {4};
}
\node[chosen] at (0,1.65) {$j$};
\node[chosen] at (3.55,1.65) {$s$};
\node[rest] at (0,0) {$j$};
\node[rest] at (3.55,0) {$r$};
\node at (1.775,.825) {$s-r=j$};
\node[chosen] at (7.35,1.65) {$u$};
\node[rest] at (10.9,1.65) {$y$};
\node[chosen] at (7.35,0) {$v$};
\node[rest] at (10.9,0) {$y$};
\node at (9.125,.825) {$u-_{j}v=\pi_j(y)$};
\draw[-{Stealth[length=2mm]},ochre,line width=.7pt] (4.15,.825) -- node[above,font=\small] {use $G_j$} (6.75,.825);
\end{tikzpicture}

%% file: figures/packing.tex
\begin{tikzpicture}[x=1.1cm,y=.67cm,font=\small]
\node[anchor=east] at (-.18,3.57) {Copy};
\foreach \pos in {1,...,10}{
 \node[font=\footnotesize] at (\pos-.5,3.57) {\pos};
}
\foreach \y/\k/\s/\u/\letter in {2/2/5/10/a,1/3/3/9/b,0/4/2/8/c}{
 \node[anchor=east] at (-.18,\y+.5) {$k_j=\k$};
 \fill[black!10] (0,\y+.03) rectangle (10,\y+.97);
 \foreach \i in {1,...,\s}{
   \pgfmathsetmacro{\xl}{\k*(\i-1)+.02}
   \pgfmathsetmacro{\xr}{\k*\i-.02}
   \ifodd\i
    \filldraw[fill=deepblue!10,draw=deepblue] (\xl,\y+.03) rectangle (\xr,\y+.97);
    \node[deepblue] at (\k*\i-.5*\k,\y+.5) {$\letter_{\i}$};
   \else
    \filldraw[fill=ochre!9,draw=ochre] (\xl,\y+.03) rectangle (\xr,\y+.97);
    \node[ochre] at (\k*\i-.5*\k,\y+.5) {$\letter_{\i}$};
   \fi
 }
}
\foreach \xx in {1,...,9} \draw[black!25] (\xx,.03) -- (\xx,.22) (\xx,1.03) -- (\xx,1.22) (\xx,2.03) -- (\xx,2.22);
\draw[black!70,loosely dashed] (4,-.12) rectangle (5,3.15);
\end{tikzpicture}